\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=6.5in,vmargin=28.5mm,hcentering]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{float}
\usepackage{needspace}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{linkblue}{RGB}{26,64,108}
\usepackage[colorlinks,linkcolor=linkblue,citecolor=black,urlcolor=linkblue]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{maintheorem}{\hyperref[thm:main]{Theorem~\ref*{thm:main}}}
\newcounter{proofstep}[subsection]
\newcommand{\proofstep}[1]{%
  \par\Needspace{4\baselineskip}\smallskip\noindent\refstepcounter{proofstep}%
  \textbf{Step~\theproofstep.} \textit{#1.}\enspace\ignorespaces}
\newcommand{\technique}[1]{\textbf{#1}}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\ind}{\mathbf{1}}
\numberwithin{equation}{section}
\hypersetup{pdfkeywords={Multi-unit auctions, subadditive valuations, communication complexity, value queries},pdfauthor={Tingyi Lin, Yichen Shi, Hongrui Xie},pdftitle={Truthful Multi-Unit Auctions Beyond Subadditivity}}

\begin{document}

\title{\vspace*{12pt}Truthful Multi-Unit Auctions Beyond Subadditivity}
\author{%
  \Large Tingyi Lin\thanks{Tropic Research Institute and UIUC.
    \texttt{tingyi3 [at] illinois [dot] edu}}
  \and
  \Large Yichen Shi\thanks{Zhongnan University of Economics and Law.
    \texttt{shiyichen [at] stu [dot] zuel [dot] edu [dot] cn}}
  \and
  \Large Hongrui Xie\thanks{Marshall School of Business, University of Southern California.
    \texttt{hongruix [at] usc [dot] edu}}}
\date{}
\maketitle

\vspace{14pt}

\begin{abstract}
How much welfare can a truthful auction of identical units
guarantee with few value queries? Suppose two lots together
are worth at most \(c\) times the sum of their separate values,
for fixed \(c\ge1\). For subadditive values (\(c=1\)), Dobzinski
and Nisan (2010) attained three quarters of optimal welfare
for any fixed number of bidders and approached it for any number.

We resolve the subadditive case of their main open problem,
which asks for the best guarantee a truthful auction can achieve.
For any fixed number of bidders greater than one, three quarters
is optimal among deterministic truthful auctions using
polylogarithmically many value queries in the supply. More
generally, the optimal guarantee is \(1/2+1/(4c)\).
One auction attains it for every \(c\) with a query count
quadratic in the number of bidders and logarithmic in the supply.
Even for two bidders, any fixed improvement requires a positive
power of the supply in both queries and bits of communication.
Without incentive constraints they can attain \(99\%\) with
logarithmically many bits for values of logarithmic bit length.
\end{abstract}

\section{Introduction}\label{sec:introduction}

Alice and Bob compete for ten identical units. Alice values one or two
units at a dollar and three or more at two dollars. Bob's value
rises from one dollar to two at seven units. Giving Alice three
units and Bob seven yields four dollars of welfare, the sum of
their values. Moving one unit either way costs a dollar. How many
questions must the auction ask to guarantee more than three quarters
of the optimum?

There are \(n\ge2\) bidders and \(m\) identical units.
Each bidder reports a nondecreasing table of values by quantity,
starting at zero for zero units. Two lots together are worth
at most \(c\) times the sum of their separate values, for fixed
\(c\ge1\). We call this the \emph{two-lot condition}. At \(c=1\)
values are \emph{subadditive}. At \(c=2\) both two-dollar values
can rise to four dollars. The best split then yields eight
dollars and its neighbors yield five.

The auction assigns units, possibly leaving some unsold, and
charges payments. It is \emph{truthful} if reporting true values
maximizes each bidder's value less her payment, whatever others
report. A \emph{value query} reads one table entry. Earlier
answers can guide later queries.

Dobzinski and Nisan~\cite[Section~5.2.4]{dn10} obtain three quarters
for two bidders with subadditive values. They fix a range of
splits before bidders report and choose the best split in it.
Can a deterministic truthful auction with few queries do better
by choosing which splits to consider after seeing the reports?

\subsection{Our Result}\label{sec:result}

\begingroup
\setlength{\fboxrule}{.55pt}
\setlength{\fboxsep}{8pt}
\noindent\fbox{%
\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\begin{maintheorem}[Main Theorem, informal]
Fix \(c\ge1\). Suppose \(n\ge2\) bidders compete for \(m\)
identical units. For each bidder, the value of any two lots
together is at most \(c\) times the sum of their separate values.
With \(O(n^2\log(2m))\) value queries, a deterministic
truthful auction guarantees
\[
              \frac12+\frac{1}{4c}
\]
of optimal welfare. Computing the allocation of any deterministic
truthful auction that guarantees a fixed fraction above this
bound requires \(m^{\Omega(1)}\) queries and
\(m^{\Omega(1)}\) bits of communication, even for two bidders.
\end{maintheorem}
\end{minipage}}\par
\endgroup\vspace{4pt}

The answer is no. With few queries, choosing the splits after
seeing the reports cannot improve the constant. One fixed
range works for every \(c\). The formula gives three quarters
at \(c=1\), five eighths at \(c=2\) and tends to one half as
\(c\) grows.

For arbitrary nondecreasing values, a truthful auction can
guarantee one half~\cite[Theorem~3.8]{dn10}. With two bidders
it suffices to sell all units as one lot. Theorem~\ref{thm:main}
rules out any fixed improvement by a deterministic truthful
auction with few queries.

In 2007 Dobzinski and Nisan~\cite{dn07,dn10} asked whether
allowing unsold units could help a deterministic truthful
auction beat one half in time polynomial in \(n\) and \(\log m\).
Lin, Shi, and Xie~\cite[Theorem~1]{lsx26} first settled this
question with a stronger query lower bound. For two bidders,
once a deterministic truthful auction guarantees more than one
half, every deterministic algorithm computing its allocation
queries all \(2m\) entries on some input.

To see how Theorem~\ref{thm:main} applies, fix any target above
one half and choose \(c\) so large that \(1/2+1/(4c)\) falls
below the target. Restricting the auction to values satisfying
the two-lot condition with this \(c\) preserves truthfulness and
the guarantee. Our query and communication lower bounds
therefore apply. Both measure worst-case expected cost and
allow a randomized algorithm to err with probability at most
\(1/3\) on each input.

\subsection{Why the Result Matters}\label{sec:meaning}

Dobzinski and Nisan~\cite[Section~1.3]{dn10} write,
\textquotedblleft The main open problem remains to determine
the best approximation ratio that can be obtained in a truthful
way.\textquotedblright{}
For subadditive values, they show that maximizing welfare
over a fixed range requires linear communication to beat
three quarters~\cite[Section~5.2.4]{dn10}. We prove the same
ceiling for every deterministic truthful auction with
polylogarithmic communication, even with unsold units.
Comparing payments under three reports forces the allocation
to reveal whether two privately chosen sets intersect.

\paragraph{The cost of truthfulness.}
For distinct goods and two bidders, Assadi et al.~\cite[Theorem~2.1]{aksw20}
study values given by the maximum of several additive functions.
With polynomial communication one can obtain \(3/4\) without
incentive constraints, while deterministic truthful mechanisms
cannot guarantee any fixed fraction above \(179/240\).
In their FOCS 2024 paper, Ron et al.~\cite[Section~1.1]{rtwz24}
obtain a separation for three bidders. They suggest studying
whether their techniques also apply to other valuation classes
and to multi-unit auctions.

Consider two bidders with subadditive values for identical
units and \(O(\log m)\) bits per value. Without incentive constraints
they can obtain \(99\%\) of optimal welfare with \(O(\log m)\)
bits. A deterministic truthful auction needs \(m^{\Omega(1)}\)
bits even for \(76\%\), however the bidders encode their messages.
More generally, without incentive constraints the bidders can
attain any fixed fraction below one at logarithmic cost.

\Needspace{7\baselineskip}
\paragraph{Why a missing split is hard to use.}
Following Dobzinski and Nisan~\cite[Section~5.2.4]{dn10},
pick any positive quantities totaling ten. Give each bidder
a value of \(2c\) dollars for her quantity or more and one
dollar for any smaller positive quantity. Two positive lots
are worth at least two dollars separately, so the reports meet
the two-lot condition. Missing the chosen split leaves at most
\(2c+1\) dollars out of \(4c\). A fixed range must therefore
contain all nine interior splits to beat our guarantee.

Each bidder's value jumps at her chosen quantity. Four
questions to Alice locate her jump by \technique{binary search}. Bob's jump is at the remaining
quantity. Even with \(m\) units, finding this split takes only
\(O(\log m)\) queries. To rule out adaptive search we must
make many quantities matter on the same pair of reports.

\paragraph{The logarithmic protocol.}
For \(O(\log m)\)-bit values, we apply the rounding of Nisan and
Segal~\cite[Proposition~11(ii)]{ns06} and Nisan~\cite[Section~4.4]{nisan15}
to Alice alone. For each whole percentage of her value for
all \(m\) units, from zero to a hundred, she finds the smallest
quantity worth at least that much. She sends Bob these quantities
and their values. For each quantity Bob evaluates the split in which he gets
the remaining units. He returns the index of the best split.
Rounding Alice's value in an optimal split down to the nearest
such percentage costs at most one percent of optimal welfare
and gives Bob at least as many units. These \(101\) pairs cost
\(O(\log m)\) bits in total. Binary search finds them with
\(O(\log m)\) queries. Finer fixed percentages give the same
bounds for any fixed target below one.

\subsection{Why the Bound Is Attainable}\label{sec:attainable}

For two bidders we simplify the rule of Dobzinski and
Nisan~\cite[Section~5.2.4]{dn10}. Keep every split in which one
bidder gets nothing or a power of two units. For ten units this
misses the optimal split of three and seven. Both neighboring
splits yield three dollars in the original example and five
when the high values double.

Take an optimal split in which both bidders get units. Round
Alice's quantity down to the nearest power of two and give Bob
the rest. Alice keeps at least half her units. Splitting her
original lot into the units she keeps and those she gives up
shows that she keeps at least \(1/(2c)\) of her value.
Bob loses nothing. Interchanging the bidders gives a second
split, so the better of the two achieves our guarantee.
If either bidder gets nothing in the optimum, the range already
contains an optimal split.

Choosing the best split in this fixed range with
\technique{Vickrey--Clarke--Groves payments} is
truthful~\cite[Section~5.3]{nisan15}. Alice pays Bob's reported
loss from receiving only his share, and Bob pays Alice's
corresponding loss. This takes \(O(\log m)\) queries.
For more bidders we round two groups in turn
(Section~\ref{sec:many}). The argument uses only the value
retained at half the quantity. The lower bound holds even
when the same factor \(c\) must cover every partition of a lot,
however many parts it has.

\subsection{Idea of the Proof}\label{sec:idea}

We give Alice and Bob a list of positions. Each bidder marks
an arbitrary subset in private and turns it into a valuation.
We arrange that Alice gets all but at most one unit precisely
when the bidders mark no common position. Detecting even one
match is the \technique{set disjointness} problem. It requires
communication linear in the length of the list~\cite{raz92}.

How can a welfare guarantee force a particular answer when many
splits give almost the same welfare? Fix Bob's report. If Alice
could get three units at two prices, she would always prefer
the lower one. She thus faces a \emph{menu} of quantities and
prices. For each of two quantities we find the lowest payment
for receiving at least that many units. By changing her gain from
the extra units we can make her choose between them.

\paragraph{What does it cost to go from three units to nine?}
We return to \(c=1\) and the original dollar amounts.
Let Alice value nine or ten units at three dollars. Her values
are still subadditive. Of two lots totaling
at least nine units, one must contain at least three. Giving Alice
three units or nine and Bob the rest now yields four dollars
either way. To beat three quarters, Alice must get at least nine
units or Bob at least seven.

We vary the extra dollar to find how much more Alice pays for
nine units than for three. Above this extra price she must get at
least nine units. Below it Bob must get at least seven
(Appendix~\ref{app:example}). When we raise the jump above a
dollar, we also add the excess to every positive entry in
Alice's table. This uniform addition restores subadditivity
without changing her ranking of positive quantities.
With \(m\) units we put the last jump at \(m-1\), so Alice can
reach it even if Bob gets one unit.

\paragraph{Encoding a common position.}
At each position Alice chooses between two values for an
intermediate quantity. Bob decides whether to include a jump
at the complementary quantity. The price comparisons will
ensure that a match at any one position prevents Alice from
reaching her last jump. If there is no match, we rule out each
possible quantity for Bob above one by comparing his report
with a report containing a single jump.

\paragraph{Why three reports?}
The key comparison uses the jumps at seven and eight in the
ten-unit example. Fix Alice's report with a small
jump at three units. Suppose Bob gets at least
eight units when he reports a jump at eight and at most one
when he reports a jump at seven. With suitably chosen jumps
at both seven and eight, we can force him to get exactly seven.
Table~\ref{tab:prices}
illustrates the payment conflict with small numbers.

\begin{table}[H]
\centering
\caption{Three reports by Bob with Alice's report fixed.
The quantities in the last column admit truthful payments
for any two rows (Appendix~\ref{app:pairs}), but no payments
work for all three.}
\label{tab:prices}
\medskip
\small
\renewcommand{\arraystretch}{1.1}
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
& \multicolumn{3}{c}{Bob's value in cents} & Units Bob \\
\cmidrule(lr){2-4}
Report & 1 to 6 units & 7 units & 8 to 10 units & receives \\
\midrule
Two jumps     & 7 & \textbf{11} & \textbf{13} & 7 \\
Jump at eight & 4 & 4 & 8 & 8 or more \\
Jump at seven & 4 & 7 & 7 & 0 or 1 \\
\bottomrule
\end{tabular*}
\end{table}

Suppose Bob's true values are in the first row. By reporting the
second row he would get two cents of extra value. His payment
must rise by at least two cents to keep him from doing so.

Suppose Bob gets one unit in the third row. With the values in the
second row he would give up four cents of value by reporting the
third. The second payment can therefore exceed the third by at most
four cents. With the values in the third row he would gain three
cents by reporting the first. The first payment must exceed the
third by at least three cents. That leaves at most one cent
between the first two payments.

The auction can leave a unit unsold. If Bob gets nothing under
the third report, both bounds rise by four cents. The difference
is still one cent because the last two reports agree on what
zero units are worth and on what one unit is worth.

For larger \(c\) we keep the jumps fixed and lower the base
value, which is the value of any positive quantity below the
first jump. The payment comparison
still works because the common base value cancels. A smaller
base makes missing a jump more costly as a fraction of welfare.
This is how the same comparison gives a different bound
for each \(c\).

\subsection{Limits of Existing Arguments and Related Literature}\label{sec:related}

For subadditive values Dobzinski and Nisan~\cite[Section~5.2.4]{dn10}
give \(3/4\) for fixed \(n\). Allowing any fixed loss
\(\gamma>0\) in the guarantee, their Theorem~5.1 gives
\(3/4-\gamma\) for arbitrary \(n\).
Krysta, Telelis, and Ventre~\cite{ktv15a,ktv15b} credit them
with a \(4/3\)-approximation, using the reciprocal convention.
Section~\ref{sec:many} gives \(3/4\) itself for arbitrary
\(n\) at \(c=1\). Our lower bound shows why every fixed
improvement is costly even outside the class of auctions
that maximize over a fixed range.

\paragraph{Arbitrary nondecreasing values.}
For two bidders and \(m>2\), Dobzinski and
Nisan~\cite[Definition~5.13 and Theorem~5.14]{dn15} assume
that scaling one bidder's report scales the other's prices
proportionally. Consider the subdomain where each bidder
values one unit at zero and \(m-1\) units as much as \(m-2\).
Their theorem states that on this subdomain a truthful
auction satisfying the scaling assumption and beating one
half maximizes a weighted sum of the bidders' values with
fixed positive weights. Under the two-lot condition, zero value
for one unit forces all values to vanish by induction.

Lin, Shi, and Xie~\cite[Theorem~1]{lsx26} dispense with the scaling
assumption. Their proof of the \(2m\) query bound compares
prices using reports that value only the full supply.
Such reports lie outside our domain for every finite \(c\)
when \(m>1\).
Adding a constant to all positive quantities can restore
subadditivity~\cite[Section~5.2.4]{dn10}. Adding a dollar in
our example raises the ratio for four and six from three
quarters to five sixths.

\paragraph{Distinct goods.}
The two-bidder separation of Assadi et al.~\cite{aksw20}
concerns maxima of additive functions, also called XOS values.
Ron et al.~\cite[Theorem~4.1 and Corollary~4.3]{rtwz24} allow
each of three bidders either a subadditive value or a value
for a single target set and its supersets. For identical units,
a bidder with zero value for one unit and positive value for
some larger quantity violates the two-lot condition for every
finite \(c\). Bhawalkar and Roughgarden~\cite[Section~3]{br11}
impose the same factor \(c\) on all partitions to study
equilibrium welfare in simultaneous auctions for distinct goods.

\paragraph{Communication and queries.}
For exact allocation, Nisan~\cite[Theorem~3]{nisan15} shows how
one changed entry breaks a tie between optimal splits.
Dobzinski~\cite[Theorem~B.2]{dob16} uses a tie in a bidder's
menu to force many queries. A single message can depend on
every entry. We encode sets in both reports so that even
deciding whether Alice gets \(m-1\) or more units requires
many bits. Lin, Shi, and Xie~\cite{lsx26} encode disjointness on a
subdomain where giving all unsold units to either bidder
maximizes a fixed weighted sum of values. Here two price
bounds at each position suffice.

\paragraph{Randomization.}
Dobzinski and Dughmi~\cite[Theorem~3.20]{dd13} obtain truthfulness
in expectation. V\"ocking~\cite{voecking19} draws a truthful auction
before bidders report their values. For two bidders, both achieve any fixed fraction
below one in expectation with polylogarithmically many queries.
Our algorithm must recover a fixed auction's allocation.

\section{Model}\label{sec:model}

There are \(n\ge2\) bidders and \(m\ge1\) identical units.
Each bidder knows her own values and reports a table. The
auction assigns quantities totaling at most \(m\) and charges
payments. Each bidder's utility is her value for her quantity
less her payment.

\paragraph{Values and welfare.}
Write \(v(q)\) for a bidder's value for \(q\) units. Quantities
are integers from zero to \(m\). The function \(v\) is nondecreasing,
with \(v(0)=0\). Fix \(c\ge1\). Our main domain consists of
all such tables satisfying the two-lot condition
\begin{equation}\label{eq:two}
 v(q+q')\le c\bigl(v(q)+v(q')\bigr)
 \qquad(q,q'\ge0,\quad q+q'\le m).
\end{equation}
For example, suppose a factory values three hours of machine
time at 40 dollars and four hours at 60 dollars. With \(c=2\),
a seven-hour run can be worth at most 200 dollars. In the
opening example the least possible \(c\) is one. Raising both high values to four
dollars makes it two.

Welfare is the sum of the bidders' values for their shares.
Write \(\OPT\) for its maximum. Monotonicity lets us assign
all units in an optimum. The welfare guarantee \(\alpha\in[0,1]\)
is the fraction of \(\OPT\) the auction must attain on every
profile. For two bidders with valuations \(v\) and \(w\) we have
\(\OPT=\max_{0\le q\le m}\{v(q)+w(m-q)\}\).

\paragraph{Two other restrictions on values.}
A stronger condition applies to every partition \(\mathcal P\)
of \(q\) units into lots. Writing \(|C|\) for the size of
lot \(C\), we require
\begin{equation}\label{eq:parts}
 v(q)\le c\sum_{C\in\mathcal P}v(|C|)\qquad(1\le q\le m).
\end{equation}
This is the definition of \(c\)-subadditivity in Bhawalkar and
Roughgarden~\cite[eq.~(3)]{br11} for identical units.
For monotone values, overlapping sets in their definition
can be made disjoint by assigning each unit to just one set.
At \(c=1\), repeated use of~\eqref{eq:two} gives~\eqref{eq:parts}.
For \(c>1\) the values \(1,2c,c(1+2c)\) for one, two and three
units satisfy~\eqref{eq:two}, yet three singletons violate~\eqref{eq:parts}.

A weaker condition asks only how much value a bidder keeps
when she retains half her units, rounded up,
\begin{equation}\label{eq:half}
 v(q)\le 2c\,v(\lceil q/2\rceil)\qquad(1\le q\le m).
\end{equation}
Apply~\eqref{eq:two} to the two halves and use monotonicity.
The converse fails even for three units with values \(1,2c,4c^2\).
We allow any report domain containing every valuation
satisfying~\eqref{eq:parts} and contained in the domain
defined by~\eqref{eq:half}. Our auction need not know \(c\).

\paragraph{Truthfulness.}
The auction is deterministic. Fix a bidder and all other reports.
Write \(Q(v)\) and \(\pi(v)\) for her assigned quantity and
payment when she reports \(v\). For true values \(v\) and
any alternative report \(v'\), truthfulness in dominant strategies requires
\[
 v(Q(v))-\pi(v)\ \ge\ v(Q(v'))-\pi(v').
\]
Payments are unrestricted and ties may be broken in any truthful
way. By \technique{weak monotonicity}~\cite[Lemma~1]{bclmns06},
if changing the report from \(v\) to \(v'\) changes the quantity
from \(q=Q(v)\) to \(q'=Q(v')\), then
\begin{equation}\label{eq:wm}
 (v'-v)(q')\ge (v'-v)(q).
\end{equation}

\paragraph{Prices.}
The price argument concerns two bidders. Fix the other bidder's
report \(w\). By the \technique{taxation principle}~\cite[Section~5.5]{nisan15},
each attainable quantity has a single price. Write \(P_q(w)\)
for the lowest payment that buys \emph{at least} \(q\) units
against \(w\). The minimum runs over the bidder's own reports,
\[
 P_q(w)=\min\{\pi(v):Q(v)\ge q\},\qquad 1\le q\le m.
\]
The minimum exists whenever \(\alpha>1/2\). Consider a
subadditive report with base value \(y>0\) for every positive
quantity below \(m\) and value \(2y\) for \(m\). For large \(y\)
the bidder must get all \(m\) units, since otherwise welfare is
at most \(y+w(m)\). Thus the set of payments is finite and nonempty.

Prices are nondecreasing in \(q\). A bidder who receives
\(q>0\) pays \(P_q(w)\), since she could otherwise pay less
for at least \(q\) units. Her choice therefore satisfies
\begin{equation}\label{eq:menu}
 v(q)-P_q(w)\ \ge\ v(q')-P_{q'}(w)
 \qquad (1\le q'\le m).
\end{equation}
Indeed, a report attaining the minimum for \(q'\) gives her at
least \(v(q')\) in value. This comparison works even if she
cannot obtain exactly \(q'\) units. For \(q<m\), a strict
price rise \(P_q(w)<P_{q+1}(w)\) implies that the minimum for
\(q\) is attained at exactly \(q\) units.

\paragraph{Computing the allocation.}
A value query reads one exact entry. In the communication model
each bidder knows her own table and the parties may write
arbitrary messages on a public blackboard. Computation is free
in both models. The algorithm or protocol may use public random
bits and must return the prescribed allocation, including its
tie breaking, with probability at least \(2/3\) on every input.
We count expected queries or bits on the worst input. Payments
need not be computed. Truthfulness concerns the direct auction,
where each bidder chooses her entire report at once. The auction
is defined on all real tables in the domain even when we
restrict the inputs on which we measure communication.

\section{The Main Theorem}\label{sec:main}

For fixed \(c\), the optimal guarantee is the same on every domain in
Section~\ref{sec:model}. One auction works on the
largest domain, and all reports in the lower bound belong
to the smallest. A subscript on an asymptotic bound indicates
which parameter its constants may depend on.

\begin{theorem}[Main Theorem]\label{thm:main}
Fix \(c\ge1\) and \(n\ge2\). On the domain~\eqref{eq:two},
and on every domain between~\eqref{eq:parts} and~\eqref{eq:half},
the same deterministic truthful auction using \(O(n^2\log(2m))\)
value queries guarantees the fraction
\[
                    \theta(c)=\frac12+\frac{1}{4c}
\]
of optimal welfare. For a fixed target \(\theta(c)<\alpha\le1\),
write \(\varepsilon=\alpha-\theta(c)\) for the improvement. For every deterministic
truthful auction guaranteeing \(\alpha\), the worst-case
expected number of queries and the worst-case expected number
of bits to compute its allocation are each at least
\[
                  m^{\Omega(\varepsilon/\log(1/\varepsilon))}
\]
for sufficiently large \(m\), even with error probability
\(1/3\) and \(O_\varepsilon(\log m)\) bits per entry.
\end{theorem}

Let \(\rho\) set how far the reports in the proof may vary
relative to their size (Section~\ref{sec:reports}). Let \(J\) be
the number of times we would have to shorten an interval of
quantities to reach a contradiction (Section~\ref{sec:plan}).
We set
\[
 \rho=\frac{\varepsilon}{100},
 \qquad J=\left\lceil\frac{\log(8/\rho)}{\log(1+\rho)}\right\rceil .
\]
In both models we obtain \(\Omega_\varepsilon(m^{1/J})\),
uniformly in \(n\) and \(c\), with
\(1/J=\Theta(\varepsilon/\log(1/\varepsilon))\).
For example, \(76\%\) at \(c=1\) and \(63.5\%\) at \(c=2\)
are both one percentage point above \(\theta(c)\). In both
cases \(1/J\) is about \(8.86\cdot10^{-6}\). The exponent
is positive but tiny. Section~\ref{sec:discussion} asks
whether it must shrink as the improvement decreases.
For exact optimization Section~\ref{sec:averages} gives linear
lower bounds in both models even for two bidders whose
average values \(v(q)/q\) are nonincreasing for \(q\ge1\).

\subsection{Encoding two sets}\label{sec:reduction}

Let \(r\) be the number of positions in each bidder's input.
Alice marks a set \(X\) and Bob a set \(Y\) of positions in
\([r]=\{1,\ldots,r\}\). Alice converts \(X\) into a report
\(A_X\) and Bob converts \(Y\) into \(B_Y\).
Alice's quantity reveals whether the sets are disjoint.
The constant \(\sigma_\varepsilon\) below controls how much of
an interval we retain at each step in Section~\ref{sec:short}.

\begin{proposition}\label{prop:prices}
Fix a two-bidder auction as in Theorem~\ref{thm:main} with
guarantee \(\alpha>\theta(c)\). There is a constant
\(\sigma_\varepsilon>0\) depending only on \(\varepsilon\)
such that, for any positive integer \(r\) with
\(\lfloor m/3\rfloor-1\ge(\sigma_\varepsilon r)^J\), there
are maps \(X\mapsto A_X\) and \(Y\mapsto B_Y\) into the
domain~\eqref{eq:parts} such that for all \(X,Y\subseteq[r]\),
\[
 \text{Alice gets at least \(m-1\) units on }(A_X,B_Y)
 \quad\Longleftrightarrow\quad X\cap Y=\varnothing .
\]
Each entry takes \(O_\varepsilon(\log(2r))\) bits. Each entry of
\(A_X\) depends on at most one membership bit of \(X\).
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:many} uses only~\eqref{eq:half} for the
upper bound. Since the queries are fixed in advance,
the bidders can send the answers using \(O(n^2\log^2(2m))\)
bits when each entry has \(O(\log(2m))\) bits. For the lower bound fix all but
two reports at zero. Keeping the two bidders' quantities and
payments preserves truthfulness and welfare, as unsold units
are allowed. Zero reports can be simulated publicly.

We take the largest \(r\) allowed by Proposition~\ref{prop:prices},
so \(r=\Theta_\varepsilon(m^{1/J})\).
Each bidder forms her table locally. Alice can announce in
one bit whether she received at least \(m-1\) units. The randomized
\technique{set disjointness} lower bound~\cite{raz92} gives
\(\Omega(r)\) bits. For expected cost, truncate after twelve
times the worst expected length. By \technique{Markov's inequality}
the error is at most \(5/12\). A majority vote over a constant number of
independent repetitions brings it below \(1/3\).

For queries, fix \(Y=[r]\). For each position \(j\in[r]\)
use the same random bits on \(X=\varnothing\) and \(X=\{j\}\). With probability at least
\(1/3\) both outputs are correct, so the first run queries an
entry affected by bit \(j\). The affected entries are disjoint
across \(j\), giving \(r/3\) expected queries on the empty set.
\end{proof}

\subsection{Which prices do we compare?}\label{sec:plan}

We compare Alice's extra prices for reaching \(m-1\) units from
different quantities and against different reports by Bob. For
larger \(c\) we use a smaller base value for positive quantities
and keep the sizes of the jumps fixed.
Fix the auction in Proposition~\ref{prop:prices} and let
\(\lambda\) be the base value when the jump has size one.
Suppose each bidder's value
jumps from \(\lambda\) to \(\lambda+1\) and the two jump
quantities sum to \(m\).
The least base allowed by~\eqref{eq:parts} for a jump at two
or more units is \(\lambda_0=1/(2c-1)\). Write \(\phi(\lambda)\)
for the welfare fraction when both bidders get units and
exactly one misses the jump. Then
\[
  \phi(\lambda)=\frac{2\lambda+1}{2\lambda+2},
  \qquad \phi(\lambda_0)=\theta(c).
\]
To keep entries short even for irrational \(c\), we take
\(\lambda\) to be \(\lambda_0\) rounded up to the nearest multiple of
\(2^{-\lceil\log_2(1/\rho)\rceil}\) throughout the lower bound. Since \(\lambda_0\le\lambda\le1\)
and \(\phi'\le1/2\) on this interval,
\begin{equation}\label{eq:slack}
 \alpha\ge\phi(\lambda)+99\rho .
\end{equation}

Alice's last jump occurs at \(U=m-1\) units. Her earlier
jumps lie in the set \(I=\{2,\ldots,\lfloor m/3\rfloor\}\).
Against Bob's report \(w\), the extra price of reaching \(U\)
from a quantity \(i\in I\) is
\[
 H_i(w)=P_U(w)-P_i(w).
\]
We omit \(w\) from \(P_q(w)\) and \(H_i(w)\) when it is fixed.
For \(t\in I\), Bob's jump occurs at \(m-t\), leaving at most
\(t\) units for Alice. Write \(E_t(T,b)\) for his report with
scale \(T>0\), base \(\lambda T\) on positive quantities and a
single jump of size \(0<b\le T\). For the report with the
largest jump we write \(\widehat E_t(T)=E_t(T,T)\).

Each interval \([a,t]\subseteq I\) pairs Alice's starting
quantity \(a\) with Bob's jump at \(m-t\). Since Bob can
keep one unit when Alice reaches \(U\), Section~\ref{sec:prices}
bounds \(H_a(\widehat E_t(T))\) between \(\rho T\) and \(4T\).

\paragraph{Lowering the reports.}
Return to ten units. Bob can report a jump at seven units
or a slightly larger jump at eight. Suppose Alice's
move from two to nine costs no more against the jump at eight.
We lower both reports and narrow the difference between the jumps.
If two and three units cost Alice the same against the jump at
seven, the ordering persists. A reversal would force the payment
conflict illustrated in Table~\ref{tab:prices}. If the prices
are close, we lose at most their difference in the comparison.

\paragraph{Reading Figure~\ref{fig:intervals}.}
Row \(\nu\) shows the interval \([a_\nu,t_\nu]\) after
\(\nu\) choices, starting from \([a_0,t_0]=I\). Column \(h\)
uses scale \(T_h\). We choose \(T_0<\cdots<T_J\) and an error
tolerance \(\eta>0\) with \(\rho T_J>4T_0+2J\eta\).
From \([a,t]\) we seek one shorter interval \([i,k]\) that
works for every column \(h\ge1\),
\begin{equation}\label{eq:step}
 H_i(\widehat E_k(T_h))\le H_a(\widehat E_t(T_{h-1}))+2\eta
 \qquad(1\le h\le J).
\end{equation}
\begin{figure}[H]
\centering
\begingroup
\definecolor{otblue}{gray}{0.10}
\definecolor{otorange}{gray}{0.42}
\definecolor{otteal}{gray}{0.68}
\definecolor{otpurple}{gray}{0.10}
\definecolor{otgray}{gray}{0.42}
\def\rowgap{1.08}
\def\colgap{1.40}
\def\firstcol{9.65}
\def\intervalwidth{6.65}
\def\indentstep{1.06}
\def\lastrow{2}
\def\lastcol{3}
\begin{tikzpicture}[
  font=\small, text=otblue, line cap=round, line join=round,
  rule/.style={draw=otteal,line width=.45pt},
  comparison/.style={draw=otgray,line width=.65pt,
     -{Stealth[length=4.2pt,width=4pt]},shorten >=4pt,shorten <=4pt},
  chain/.style={comparison,draw=otblue,line width=1.1pt,
     -{Stealth[length=5.7pt,width=5.6pt]},shorten >=5pt,shorten <=5pt},
  level/.style={circle,inner sep=0pt,minimum size=5.4pt,
     line width=.7pt,draw=otorange},
  chosen/.style={level,fill=otblue,draw=otblue,minimum size=6.8pt}]
\node[font=\small\bfseries] at ({\intervalwidth/2},1.28)
   {Intervals of quantities};
\node[font=\small\bfseries] at ({\firstcol+\lastcol*\colgap/2},1.28)
   {Extra prices};
\draw[rule] (-.24,.91) -- ({\intervalwidth+.24},.91);
\draw[rule] ({\firstcol-.78},.91) -- ({\firstcol+\lastcol*\colgap+.78},.91);
\foreach \h in {0,...,\lastcol}{
  \node at ({\firstcol+\h*\colgap},.54) {$T_{\h}$};
}
\foreach \j in {0,...,\lastrow}{
  \coordinate (start-\j) at ({\j*\indentstep},{-\j*\rowgap});
  \coordinate (end-\j) at ({\intervalwidth-\j*\indentstep},{-\j*\rowgap});
  \draw[otblue,line width=.95pt] (start-\j) -- (end-\j);
  \foreach \side/\symbol in {start/a,end/t}{
    \draw[otblue,line width=1pt] ([yshift=-3.6pt]\side-\j)
       -- ([yshift=3.6pt]\side-\j);
    \node[above=3.6pt] at (\side-\j) {$\symbol_{\j}$};
  }
  \node at ({\firstcol-1.55},{-\j*\rowgap}) {$\nu=\j$};
  \foreach \h in {0,...,\lastcol}{
    \ifnum\h=\j
      \node[chosen] (cost-\j-\h) at ({\firstcol+\h*\colgap},{-\j*\rowgap}) {};
    \else
      \node[level] (cost-\j-\h) at ({\firstcol+\h*\colgap},{-\j*\rowgap}) {};
    \fi
  }
}
\foreach \j in {1,...,\lastrow}{
  \pgfmathtruncatemacro{\prevrow}{\j-1}
  \foreach \side in {start,end}{
    \draw[rule,densely dashed] ([yshift=-5pt]\side-\prevrow)
       -- ([yshift=16pt]\side-\j);
  }
  \foreach \h in {1,...,\lastcol}{
    \pgfmathtruncatemacro{\prevcol}{\h-1}
    \ifnum\h=\j
      \draw[chain] (cost-\j-\h.center) -- (cost-\prevrow-\prevcol.center);
    \else
      \draw[comparison] (cost-\j-\h.center) -- (cost-\prevrow-\prevcol.center);
    \fi
  }
}
\end{tikzpicture}
\endgroup
\caption{Two successive choices of a shorter interval. Only the first
four scales are shown. The dot in row \(\nu\) and column \(h\)
is Alice's extra price \(H_{a_\nu}(\widehat E_{t_\nu}(T_h))\)
for moving from \(a_\nu\) to \(m-1\) units.
Each arrow bounds the extra price at its tail by the one at its
head plus \(2\eta\). Follow the solid dots from right to left.}\label{fig:intervals}
\end{figure}

If we could make \(J\) choices,
the arrows would bound the final extra price at \(T_J\) by the
initial one at \(T_0\) plus \(2J\eta\), contradicting the
bounds above. Thus for some interval none of the shorter
intervals we test can satisfy all the comparisons.

This failure gives us the positions for the two sets. A failed
comparison leaves room between two extra prices. Alice uses the gap
to choose her value at that position. Bob can combine his
chosen jumps in a single report because we arrange for all
the comparisons to start at the same scale.

\section{The Price of Moving to \texorpdfstring{\(m-1\)}{m-1} Units}\label{sec:prices}

Let \(w\) be Bob's report and \(m-t\) the quantity at which
his value first jumps above its base. We call \(U=m-1\) units
for Alice and \(m-t\) for Bob the two thresholds. We construct reports for which Alice gets
at least \(U\) units when her extra value for moving from \(i\)
to \(U\) exceeds \(H_i(w)\). When it falls short, Bob gets at
least \(m-t\) units.

For two bidders in a combinatorial auction, Ron et
al.~\cite[Proposition~B.2]{rtwz24} use a welfare guarantee to bound
a bundle's price relative to the empty bundle. Their argument
requires reports that value only sets containing the bundle.
A report that values only quantities of \(U\) or more violates~\eqref{eq:parts}.
To measure \(H_i(w)\) we give Alice a first jump at \(i\)
and vary a second one at \(U\). We place
her first jump early enough that a single base value can
cover the two jumps separately, even under~\eqref{eq:parts}.

\subsection{The reports}\label{sec:reports}

Write \(\ind_{\{\cdot\}}\) for the indicator of the condition
in braces. Bob's report with scale \(T\) and a single jump
of size \(b\) is
\[
 E_t(T,b)(q)=\lambda T\ind_{\{q>0\}}+b\ind_{\{q\ge m-t\}},
 \qquad t\in I,\quad 0<b\le T .
\]
We also allow Bob to report the
pointwise maximum of any finite number of such tables
with the same \(T\). All positive values lie between \(\lambda T\)
and \((1+\lambda)T\). Since \(1+\lambda\le2c\lambda\), any
two positive lots suffice for~\eqref{eq:parts}.
For any such report \(w\), let \(m-t\) be the first quantity
where the value exceeds \(\lambda T\) and \(b\) the jump there.

Alice's scale \(L>0\) sets her base value \(\lambda L\).
Write \(A_i(L,x,d)\) for her test report with jumps of size
\(x\ge0\) at \(i\) and \(d\ge0\) at \(U\),
\[
 A_i(L,x,d)(q)=\lambda L\ind_{\{q>0\}}+x\ind_{\{q\ge i\}}
                          +d\ind_{\{q\ge U\}},\qquad i\in I.
\]
We also allow jumps at several quantities in \(I\).
Write \(x_0\) for the size of her first jump in \(I\) and
\(x_\Sigma\) for the sum of her jumps there. For \(A_i(L,x,d)\)
both equal \(x\). Both are zero if she has no jump in \(I\).
Her value stays constant between jumps.

We claim that \(L\ge\max\{x_\Sigma,d\}\) suffices
for~\eqref{eq:parts}. Consider a partition into at least two
nonempty lots. Below \(U\) the combined value is at most
\((1+\lambda)L\le2c\lambda L\). At or above \(U\), if there
are two or three lots, one contains at least
\(\lfloor m/3\rfloor\) units. That lot already earns all of
\(x_\Sigma\), so
\[
 \lambda L+x_\Sigma+d\le c(2\lambda L+x_\Sigma).
\]
With four or more lots even the base values suffice, since
\((\lambda+2)L\le4c\lambda L\). This explains the choice
of the right endpoint of \(I\).

We compare nearby reports using a common unit of value
\(z>0\). The following bounds keep Bob's scale and jump
close to \(z\) and allow Alice's scale to grow with \(d\),
\begin{equation}\label{eq:range}
\begin{aligned}
 z&\le T\le(1+\rho)z, & (1-2\rho)z&\le b\le T,\\
 (1-12\rho)z&\le x_0\le x_\Sigma\le(1-8\rho)z,
 &\max\{z,d\}&\le L\le\max\{z,d\}+\rho z .
\end{aligned}
\end{equation}
Alice's first jump must occur at or before \(t\). The
interval for \(x_\Sigma\) leaves room for several jumps, while
the allowance in \(L\) lets us move a small part of the final
jump to an earlier quantity. Appendix~\ref{app:alternatives}
shows how a higher base can let the auction miss both thresholds
and still earn four fifths of optimal welfare.

Table~\ref{tab:notation} collects the notation introduced so far.

\begin{table}[t]
\centering
\caption{Notation for the lower bound.}\label{tab:notation}
\medskip
\small
\renewcommand{\arraystretch}{1.1}
\begin{tabular*}{\linewidth}{@{}l@{\hspace{1.8em}}l@{\extracolsep{\fill}}l@{}}
\toprule
Symbol & Meaning & Defined in \\
\midrule
\multicolumn{3}{@{}l}{\textit{Guarantee}} \\
\(\alpha\) & fraction of optimal welfare that the auction guarantees & Section~\ref{sec:model} \\
\(\theta(c),\ \varepsilon\) & best guarantee and the improvement \(\alpha-\theta(c)\) over it & Theorem~\ref{thm:main} \\
\addlinespace
\multicolumn{3}{@{}l}{\textit{Sets to encode}} \\
\(r\) & number of positions & Section~\ref{sec:reduction} \\
\(X,\ Y\) & positions marked by Alice and by Bob & Section~\ref{sec:reduction} \\
\(A_X,\ B_Y\) & reports that encode \(X\) and \(Y\) & Section~\ref{sec:reduction} \\
\addlinespace
\multicolumn{3}{@{}l}{\textit{Quantities and prices}} \\
\(U\) & quantity \(m-1\) at which Alice's last jump occurs & Section~\ref{sec:plan} \\
\(I\) & set \(\{2,\ldots,\lfloor m/3\rfloor\}\) that contains her earlier jumps & Section~\ref{sec:plan} \\
\(P_q(w)\) & lowest payment for at least \(q\) units against report \(w\) & Section~\ref{sec:model} \\
\(H_i(w)\) & extra price \(P_U(w)-P_i(w)\) of reaching \(U\) from \(i\) & Section~\ref{sec:plan} \\
\addlinespace
\multicolumn{3}{@{}l}{\textit{Reports}} \\
\(\lambda\) & base value of a positive quantity when the jump has size one & Section~\ref{sec:plan} \\
\(\phi(\lambda)\) & welfare fraction when both bidders get units and exactly one misses the jump & Section~\ref{sec:plan} \\
\(E_t(T,b)\) & Bob's report with scale \(T\) and a jump of size \(b\) at \(m-t\) & Section~\ref{sec:plan} \\
\(\widehat E_t(T)\) & Bob's report \(E_t(T,T)\) with the largest jump & Section~\ref{sec:plan} \\
\(A_i(L,x,d)\) & Alice's report with scale \(L\) and jumps of size \(x\) at \(i\) and \(d\) at \(U\) & Section~\ref{sec:reports} \\
\(x_0,\ x_\Sigma\) & size of Alice's first jump in \(I\) and sum of her jumps there & Section~\ref{sec:reports} \\
\(z\) & common unit of value for nearby reports & Section~\ref{sec:reports} \\
\addlinespace
\multicolumn{3}{@{}l}{\textit{Parameters of the proof}} \\
\(\rho\) & how far the reports may vary relative to their size & Section~\ref{sec:main} \\
\(\eta\) & error tolerance when we compare extra prices & Section~\ref{sec:plan} \\
\(T_h\) & scale of column \(h\) in Figure~\ref{fig:intervals} & Section~\ref{sec:plan} \\
\(J\) & number of times we would have to shorten an interval to reach a contradiction & Section~\ref{sec:main} \\
\bottomrule
\end{tabular*}
\end{table}

\subsection{When does Alice get \texorpdfstring{\(m-1\)}{m-1} units?}

The welfare guarantee leaves only two possibilities. For the
report \(A_i(L,x,d)\), Alice's preference between them reveals on which
side of \(H_i(w)\) her extra value lies.

\begin{lemma}\label{lem:switch}
Suppose Alice and Bob submit reports of the forms in
Section~\ref{sec:reports} that satisfy~\eqref{eq:range}. Let
\(w\) be Bob's report with first jump at \(m-t\), and let
Alice's first jump occur at or before \(t\). Either Alice
gets at least \(U\) units or Bob gets at least \(m-t\), and
exactly one occurs. Alice gets at least one unit in both cases.
For each \(i\in I\) with \(i\le t\),
\begin{equation}\label{eq:bounds}
 P_i(w)-P_1(w)\le(1-12\rho)z,\qquad
 \rho z\le H_i(w)\le4z .
\end{equation}
If Alice reports \(A_i(\max\{z,d\},(1-10\rho)z,d)\), she gets
at least \(U\) units when \(d>H_i(w)\), and Bob gets at least
\(m-t\) when \(d<H_i(w)\).
\end{lemma}

\begin{proof}
We first use the welfare guarantee to rule out missing both
thresholds. Two choices of Alice's last jump then bound
the extra price of reaching \(U\).

\proofstep{The two thresholds}
We measure all monetary amounts, including the given auction's
prices, in units of \(z\). Thus \(z=1\) in the estimates. Missing both thresholds gives
welfare at most \(W_{\rm miss}=\lambda(L+T)+x_\Sigma\). The splits
\((t,m-t)\) and \((U,1)\) give a lower bound \(W\) on optimal welfare,
\[
 \OPT\ge W=\max\{\lambda(L+T)+x_0+b,\ W_{\rm miss}+d\}.
\]
For \(d\le1\), we have \(L\le1+\rho\), so
\begin{equation}\label{eq:miss}
 W_{\rm miss}\le 2\lambda+1+2\rho
  <\alpha(2\lambda+2-14\rho)\le\alpha W .
\end{equation}
The strict inequality follows from~\eqref{eq:slack} and
\(\alpha\le1\). For \(d\ge1\), using \(L\le d+\rho\) and
\(x_\Sigma\le1-8\rho\) gives
\[
 W_{\rm miss}\le(2\lambda+1)d,\qquad
 \frac{W_{\rm miss}}{W_{\rm miss}+d}\le\phi(\lambda)<\alpha .
\]
Giving Alice nothing yields at most \((1+\lambda)(1+\rho)\),
also too little by the last two inequalities of~\eqref{eq:miss},
which hold for every \(d\). Feasibility rules out meeting
both thresholds.

\proofstep{Bounding the prices}
We fix \(i\le t\) and take \(x=1-12\rho\).
When Alice reports \(A_i(1,x,\rho)\), giving her fewer than \(i\)
units yields at most \(\lambda+(1+\lambda)T\). Giving her at
least \(U\) yields at most \(\lambda(1+T)+x+\rho\).
Both are at most \(2\lambda+1+2\rho\), so~\eqref{eq:miss}
forces her quantity into \([i,U)\). Comparing it with \(1\)
and \(U\) in~\eqref{eq:menu} gives \(P_i-P_1\le x\)
and \(H_i\ge\rho\).

For the opposite bound we raise the last jump to four.
Since \(\rho\le1/200\), the loss from missing it is too large.
With \(A_i(4,x,4)\), welfare below \(U\) is at most
\[
 4\lambda+x+(1+\lambda)T\le5\lambda+2
 <\phi(\lambda)(5\lambda+5-12\rho)
 \le\alpha\bigl(\lambda(4+T)+x+4\bigr).
\]
The split \((U,1)\) attains the welfare in parentheses.
Alice must reach \(U\), so comparison with \(i\) gives \(H_i\le4\).

For the last assertion, \(1-10\rho\) strictly exceeds \(P_i-P_1\).
Among positive quantities only the levels beginning at \(i\)
and \(U\) can maximize utility. Their utility difference in
favor of \(U\) is \(d-H_i(w)\).
\end{proof}

We next compare two reports by Bob. The distinction between the
size of the jump and the total value matters because Bob
may end up with one unit or with none.

\begin{corollary}\label{cor:order}
Let \(i\le k\le t\) belong to \(I\), and suppose
\(E_k(T,b)\) and \(E_t(T',b')\) satisfy Bob's bounds
in~\eqref{eq:range} for a common \(z\). If \(b'>b\) and
\(\lambda T'+b'>\lambda T+b\), then
\begin{equation}\label{eq:order}
 H_i(E_k(T,b))\le H_i(E_t(T',b')) .
\end{equation}
\end{corollary}

\begin{proof}
If the order were reversed, we could choose \(d\) strictly between
the two extra prices and use the last report in
Lemma~\ref{lem:switch}. Bob would go from at least \(m-k\) units
to at most one. At the old quantity the change in his value is
\(\lambda(T'-T)+b'-b\), strictly larger than both
\(\lambda(T'-T)\) and zero.
This violates \technique{weak monotonicity}~\eqref{eq:wm}.
\end{proof}

\section{Comparing Prices after Lowering Two Reports}\label{sec:comparison}

We show that an ordering of two extra prices survives up to a
small error when we lower both of Bob's reports.

Fix \(i\le k<s\le t\) in \(I\). We compare the extra price Alice
pays to move from \(i\) to \(U\) under two reports by Bob.
Report \(D\) has a jump of size \(b\) at \(m-k\), and \(R\)
has a smaller jump of size \(\bar b\) at \(m-t\). Write \(F,G\)
for the respective extra prices and \(\Delta\) for the
difference in jump sizes, so
\[
 D=E_k(T,b),\qquad R=E_t(T,\bar b),\qquad
 F=H_i(D),\qquad G=H_i(R),\qquad \Delta=b-\bar b>0 .
\]
Giving Alice \(s\) units leaves Bob enough for \(m-t\) and
too few for \(m-k\). On lowering both jumps we write
\(D'=E_k(T',b')\) and \(R'=E_t(T',\bar b')\), with corresponding
extra prices \(F',G'\) and jump difference \(\Delta'\).
Suppose both pairs satisfy Bob's bounds
in~\eqref{eq:range} for the same \(z\), with
\[
 T\ge T',\qquad b>b',\qquad \bar b>\bar b',\qquad \Delta>\Delta'>0 .
\]
The extra value of reaching \(m-k\) instead of \(m-t\) falls
from \(\Delta\) to \(\Delta'\). By Corollary~\ref{cor:order},
\(F'\le F\) and \(G'\le G\).

\begin{lemma}\label{lem:lower}
Let \(p=P_s(R)-P_i(R)\) be Alice's extra price for moving
from \(i\) to \(s\) against \(R\). Suppose \(\bar b>(1-2\rho)z\) and
that \(H_s(E_t(T,u))\), as a function of the jump size \(u\),
is left continuous at \(\bar b\).
For any initial error \(e\ge0\) with \(e+p<\rho z\),
\[
                  F\le G+e\quad\Longrightarrow\quad F'\le G'+e+p .
\]
\end{lemma}

The comparison adds at most \(p\) to the error. We sum
these extra prices over disjoint intervals.
Appendix~\ref{app:equal} explains why the strict fall in
\(\Delta\) matters.

\begin{proof}
Suppose \(F\le G+e\) but \(F'>G'+e+p\). We first arrange
for Bob to get an intermediate quantity. We then bound his
extra payment for reaching the higher threshold in two ways.

\proofstep{Bounding the extra prices under a single report}
Let \(d_{\rm tot}\) be Alice's total gain from \(i\) to \(U\).
We move a portion \(\tau\) of this gain to \(s\), choosing
\begin{equation}\label{eq:reverse}
 e+p<\tau<\min\{\rho z,F'-G'\},\qquad G'+\tau<d_{\rm tot}<F'.
\end{equation}
Write \(A^\tau\) for her report with base
\(\lambda\max\{z,d_{\rm tot}\}\) and jumps
\(x=(1-10\rho)z\), \(\tau\), and \(d=d_{\rm tot}-\tau\)
at \(i,s,U\), respectively. It satisfies~\eqref{eq:range}
because moving \(\tau<\rho z\) to \(s\) reduces the required
scale by at most \(\tau\).

Let \(V=\max\{F,G\}\) be the larger of the original extra prices. Since
\(H_s(R)=G-p>V-\tau\), by \technique{left continuity} we can
choose \(u<\bar b\) above both \(\bar b'\) and \((1-2\rho)z\) with
\begin{equation}\label{eq:nearby}
                   H_s(E_t(T,u))>V-\tau .
\end{equation}
We lower both jumps by \(0<\xi<\bar b-u\). Bob reports the
pointwise maximum \(M\) of the two tables,
\[
 M=\max\{E_t(T,\bar b-\xi),E_k(T,b-\xi)\}.
\]
We claim
\begin{equation}\label{eq:both}
             H_i(M)\le V,\qquad H_s(M)\ge H_s(E_t(T,u)).
\end{equation}

For the first inequality we vary Alice's last jump \(y\)
and test \(M\) against
\(A_i(\max\{z,y\},x,y)\) for \(y>V\).
Lemma~\ref{lem:switch} gives Bob at most one unit under either
\(D\) or \(R\). Switching to \(M\) leaves his value there
unchanged. It lowers his value by \(\xi\) on \([m-k,m]\)
relative to \(D\) and on \([m-t,m-k)\) relative to \(R\).
By \technique{weak monotonicity}~\eqref{eq:wm} both ranges are
excluded. Alice must reach \(U\), so \(H_i(M)\le y\). We let
\(y\) decrease to \(V\).

For the second inequality we test \(M\) against
\(A_s(\max\{z,y\},x,y)\) for \(0\le y<H_s(E_t(T,u))\).
Bob gets at least \(m-t\) units under \(E_t(T,u)\). Since
\(\bar b-\xi>u\), switching to \(M\) raises his value at
every such quantity and leaves it unchanged below \(m-t\).
By~\eqref{eq:wm} he keeps at least \(m-t\) units. Thus
\(H_s(M)\ge y\), and we let \(y\) rise to \(H_s(E_t(T,u))\).

\proofstep{Holding Alice's report fixed}
We use \(A^\tau\) against \(M,D',R'\).
By~\eqref{eq:nearby} and~\eqref{eq:both},
\[
 P_s(M)-P_i(M)<\tau,\qquad H_s(M)>V-\tau\ge d .
\]
Against \(M\), Alice prefers reaching \(s\) to stopping at \(i\)
or going on to \(U\). Quantities below \(i\) are ruled out
by~\eqref{eq:bounds} and Lemma~\ref{lem:switch}. Prices are
nondecreasing between jumps, so Alice gets at
least \(s\) and less than \(U\). Bob must reach \(m-t\), but
\(s>k\) rules out \(m-k\). With Alice's report fixed, write \(Q(M)\) and \(\pi(M)\)
for Bob's quantity and payment.

Against \(D'\), the total gain \(d_{\rm tot}<F'\) makes Alice prefer \(i\)
to \(U\). Bob gets at least \(m-k\) and pays \(\pi(D')\).
Against \(R'\), the last jump \(d>G'\) makes \(U\)
strictly preferable to both \(i\) and \(s\), since \(P_s(R')\ge P_i(R')\).
Again~\eqref{eq:bounds} rules out smaller positive quantities.
Bob gets at most one unit and pays \(\pi(R')\).

\proofstep{Pricing the same change twice}\label{step:payments}%
Truthfulness at \(M\) against \(D'\) gives
\(\pi(D')-\pi(M)\ge\Delta\). Write \(v_{\rm low}\) for the value
both \(D'\) and \(R'\) assign to Bob's quantity \(Q(R')\).
It is zero if he gets nothing and \(\lambda T'\) if he gets one unit.
The deviations from \(D'\) to \(R'\) and from \(R'\) to \(M\)
give, respectively,
\[
 \pi(D')-\pi(R')\le \lambda T'+b'-v_{\rm low},\qquad
 \pi(M)-\pi(R')\ge \lambda T'+\bar b'-v_{\rm low} .
\]
In either case the common value cancels, leaving
\[
 \pi(D')-\pi(M)\le\Delta'<\Delta\le \pi(D')-\pi(M) . \qedhere
\]
\end{proof}

\section{Finding the Positions for Set Disjointness}\label{sec:intervals}

To encode the \(r\) positions in Proposition~\ref{prop:prices},
we find short intervals where Lemma~\ref{lem:lower} incurs
little cumulative error. If none gives~\eqref{eq:step}, each
supplies a price gap. We use one gap per bit.

\subsection{Paths of reports}\label{sec:grid}

We build sequences of reports that start at scale one and
descend to the scales of Figure~\ref{fig:intervals}, so that we
can apply Lemma~\ref{lem:lower} step by step.
For fixed \(k<t\) in \(I\), a triple \((T,b,\bar b)\) specifies
Bob's reports \(E_k(T,b)\) and \(E_t(T,\bar b)\). A \emph{path}
is a sequence of triples to which we apply Lemma~\ref{lem:lower}
in order. Our paths differ only in their first triple, so we
can count the errors along the common part just once.

Each path supplies one extra price \(H_i\) that Alice faces
against a report by Bob at scale one. We need \(r+1\) of these
close together, one as a reference and one per bit.
By~\eqref{eq:bounds} they lie in \([0,4]\). We divide this
interval into \(K\) equal parts and use \(N\) paths, with
\[
 K=\lceil10/\rho\rceil,\qquad N=K(r+1).
\]
Some part contains at least \(r+1\) of these extra prices. Its width
\(4/K\le 2\rho/5\) leaves room to vary Alice's gains within
a span of \(\rho/2\). To separate the starting jumps and
control the error along each path, we use a spacing parameter
\(\delta=\rho/(100N)\) and set the tolerance in~\eqref{eq:step}
to \(\eta=\delta/(100J)\).

\paragraph{Starting triples.}
All paths start at scale \(T=1\) so that Bob can combine
several jumps in one report. On path \(j\) write \(b_j\) and
\(\bar b_j\) for the larger and smaller starting jumps.
We space the larger jumps \(5\delta\) apart by setting
\[
 b_j=1-\rho/2+5(N-j)\delta,\qquad 1\le j\le N .
\]

\paragraph{Common triples.}
After the first triple we take \(b=T\) and decrease \(T\)
from \(1-3\rho/4\) to \(T_0\). The last \(J+1\) scales,
in decreasing order, correspond to columns \(J\) through
\(0\) in the order illustrated in Figure~\ref{fig:intervals}. We set
\[
 T_J=\frac{\delta}{4\rho},\qquad
 T_h=T_J(1+\rho)^{h-J}\quad(0\le h\le J).
\]
To fill in the intervening scales we multiply \(T_J\)
successively by \(1+\rho\) up to \(1-3\rho/4\), shortening
the last step if needed. The sum of \(T\) over the common
triples is \(O_\varepsilon(1)\).
Since \(8/\rho\le T_J/T_0<(1+\rho)8/\rho\) and \(J>1/\rho\),
\begin{equation}\label{eq:grid}
          2\eta<\rho T_0,\qquad \rho T_J>4T_0+2J\eta .
\end{equation}

\paragraph{The smaller jump.}
At each triple we choose \(\Delta=b-\bar b\) small enough to keep both
reports in~\eqref{eq:range}, yet large enough to cover a move
of one column in Figure~\ref{fig:intervals}. Start with
\[
       \Delta=\min\{(2\rho-\rho^2)b,\ \delta(1+b)/2\}.
\]
Both \(\Delta\) and \(\bar b\) rise strictly in \(b\).
At each start \(\delta/2<\Delta<\delta\). On the common part
\(\bar b>(1-2\rho)T\). At the scales in the figure the first
term is smaller, so for \(1\le h\le J\) we have
\begin{equation}\label{eq:premium}
 \Delta>2(T_h-T_{h-1})\ge(1+\lambda)(T_h-T_{h-1})
\end{equation}
since \(2\rho-\rho^2>2\rho/(1+\rho)\).

The strict inequalities persist under small perturbations.
Keeping \(T,b\) fixed in each triple, we perturb the finitely
many differences \(\Delta\) so that
\(u\mapsto H_s(E_t(T,u))\) is left continuous at \(\bar b\)
for all \(s\le t\) in \(I\). By Corollary~\ref{cor:order}
these functions are nondecreasing near \(\bar b\), so only
countably many choices are excluded. Between consecutive
triples \(b,\bar b,\Delta\) all fall strictly. The ratio
of the scales is at most \(1+\rho\), including the step
from \(1\) to \(1-3\rho/4\). Thus Lemma~\ref{lem:lower}
applies with \(z\) the smaller scale whenever its error
condition holds.

\subsection{Controlling the total error}\label{sec:short}

We show that a long interval contains many shorter ones on which
the errors along a path add up to at most \(\eta\).
Fix an interval \(I'=[a,t]\subseteq I\) of length
\(|I'|=t-a+1\). A \emph{block} is a subinterval \([i,s]\)
with \(i<s\). Reserve its last quantity \(s\), leaving
\([i,k]\) with \(k=s-1\). For each triple on a given path we use the reports
\(E_k(T,b)\) and \(E_t(T,\bar b)\). The total error contributed by
this block is
\[
       \sum_{(T,b,\bar b)\text{ on the path}}
       \bigl(H_i(E_t(T,\bar b))-H_s(E_t(T,\bar b))\bigr).
\]
Each summand is the extra price \(p\) in Lemma~\ref{lem:lower}.

\begin{lemma}\label{lem:short}
There is a constant \(\sigma_\varepsilon>0\) depending only
on \(\varepsilon\) with the following property. Set
\(S=\sigma_\varepsilon r\), an upper bound on the factor by
which we shorten an interval. Every \(I'\) of length at least \(S\)
contains \(N\) disjoint blocks \([i_j,s_j]\), numbered from
left to right. For \(k_j=s_j-1\), each \([i_j,k_j]\) has length
at least \(|I'|/S\). The total error of block \(j\) on path
\(j\) is at most \(\eta\).
\end{lemma}

\begin{proof}
We scan blocks of equal length from left to right, starting with
path 1. If the error exceeds \(\eta\), we discard the block and
try the next one with the same path. Otherwise we keep
the block and advance to the next path.

For a common triple the sum over all tested blocks is at most
\(4T\) by~\eqref{eq:bounds} and monotonicity of prices.
The starting triples together contribute at most four. Indeed,
when we move from \([i,s]\) to \([\tilde i,\tilde s]\), the
next block's smaller starting jump \(\bar b_{\rm next}\)
is at most the current \(\bar b\), so
\[
 H_s(E_t(1,\bar b))\ge H_{\tilde i}(E_t(1,\bar b))
                  \ge H_{\tilde i}(E_t(1,\bar b_{\rm next}))
\]
by Corollary~\ref{cor:order}. Thus even the contributions from
different starting triples telescope.

Let \(\mathcal E_\varepsilon\) be a uniform bound on the total
error across tested blocks. We can take any upper bound on
four plus the sum of \(4T\) over the common triples, uniformly
in \(r\).
At most \(\lceil\mathcal E_\varepsilon/\eta\rceil\) blocks
can fail. It therefore suffices to test
\(N_{\rm test}=N+\lceil\mathcal E_\varepsilon/\eta\rceil
=O_\varepsilon(r)\) blocks of length \(\lfloor |I'|/N_{\rm test}\rfloor\).
We choose \(\sigma_\varepsilon\) so that \(S=\sigma_\varepsilon r\ge4N_{\rm test}\).
After reserving the last quantity, each block retains length
\(\lfloor |I'|/N_{\rm test}\rfloor-1\ge |I'|/S\).
\end{proof}

\subsection{Separated prices}\label{sec:separate}

We show that some interval has a gap between the two extra
prices in every block selected by Lemma~\ref{lem:short}.

For block \(j\), let \(F_j,G_j\) be the two extra prices of
moving from \(i_j\) to \(U\) at the start of path \(j\),
\[
 F_j=H_{i_j}(E_{k_j}(1,b_j)),\qquad
 G_j=H_{i_j}(E_t(1,\bar b_j)).
\]

\begin{lemma}\label{lem:gaps}
If \(|I|\ge S^J\), there is an interval \(I'=[a,t]\subseteq I\)
of length at least \(S\) whose blocks from Lemma~\ref{lem:short}
satisfy \(F_j>G_j+\eta\) for every \(1\le j\le N\).
\end{lemma}

\begin{proof}
If \(F_j\le G_j+\eta\) for some block \(j\), take \(i=i_j\),
\(k=k_j\) and \(s=s_j\).
Lemma~\ref{lem:lower} carries this comparison down the path
with error at most \(2\eta\), since the initial error and the
total error of this block on the path are each at most \(\eta\).
At each step \(e+p\le2\eta<\rho T_0\), so the error
condition holds even at the smallest scale.

At the scale \(T_h\) of column \(h\ge1\) the smaller jump
is \(T_h-\Delta\).
Moving from \(E_t(T_h,T_h-\Delta)\) to \(\widehat E_t(T_{h-1})\)
raises both the jump and the total value because
of~\eqref{eq:premium}.
Against \(\widehat E_t(T_{h-1})\) we have \(P_a\le P_i\)
since \(a\le i\). Corollary~\ref{cor:order} now gives
\[
 H_i(\widehat E_k(T_h))\le H_i(E_t(T_h,T_h-\Delta))+2\eta
                 \le H_a(\widehat E_t(T_{h-1}))+2\eta .
\]
This is~\eqref{eq:step} for every \(h\).

If every interval of length at least \(S\) admitted such a
choice, we could start with \(I\) and iterate \(J\) times,
retaining length at least \(S^{J-h}\) after \(h\) choices.
At choice \(h\) we use~\eqref{eq:step} for column \(h\),
following the diagonal \(\nu=h\) in Figure~\ref{fig:intervals}. Applying~\eqref{eq:bounds}
at the two ends gives
\(\rho T_J\le4T_0+2J\eta\), contrary to~\eqref{eq:grid}.
\end{proof}

\subsection{One report for each set}\label{sec:encode}

\begin{proof}[Proof of Proposition~\ref{prop:prices}]
Take the interval from Lemma~\ref{lem:gaps}. We will use each
of \(r\) consecutive blocks for one bit. Alice sets the value
of reaching \(U\) from that block. Bob selects jumps to include
in his report. All choices of constants below are public and
independent of the two sets.

\proofstep{Choosing positions}
Let \(Z_j=E_{k_j}(1,b_j+\delta)\) be Bob's comparison
report, raising the larger starting jump by \(\delta\).
For \(2\le j\le N\) we have
\begin{equation}\label{eq:sep}
 G_j+\eta<F_j\le H_{i_j}(Z_j)\le G_{j-1}.
\end{equation}
Indeed \(b_j+\delta<\bar b_{j-1}\), so Corollary~\ref{cor:order}
bounds \(H_{i_j}(Z_j)\) by \(H_{i_j}(E_t(1,\bar b_{j-1}))\).
Moving the starting quantity left to \(i_{j-1}\) only raises
this last bound.

Divide \([0,4]\) into \(K\) equal parts.
By~\eqref{eq:bounds} and the \technique{pigeonhole principle}
one part contains at least \(r+1\) of the \(G_j\)'s. They are
consecutive by~\eqref{eq:sep}. Relabel \(r+1\) consecutive
blocks and all their associated quantities and reports by
\(0,\ldots,r\). Retain only the reference \(G_0\) from
the first block. The remaining \(r\) blocks now index the bits.

\proofstep{Alice's set}
For \(j=1,\ldots,r\) we fix one number in each of the two
intervals below. Membership in \(X\) determines which number
Alice uses for her gain \(d_j\) from \(i_j\) to \(U\).
\[
 \begin{array}{ll}
 G_j+\eta/2<d_j<G_j+3\eta/4 & (j\in X),\\
 G_{j-1}+\eta/8<d_j<G_{j-1}+\eta/4 & (j\notin X).
 \end{array}
\]
Every choice at \(j\) exceeds both choices at \(j+1\).
All the numbers lie within \(\rho/2\) of one another since
\(4/K\le 2\rho/5\). Let \(d_*\) be the largest of the \(2r\)
numbers, independent of \(X\).

Choose a common offset \(x_{\rm ref}\) with
\(1-11\rho<x_{\rm ref}<1-10\rho\). Alice uses scale
\(L=\max\{1,d_*\}\) and values
\[
 A_X(i_j)=\lambda L+x_{\rm ref}+d_*-d_j,\qquad A_X(U)=\lambda L+x_{\rm ref}+d_* .
\]
These are the only jumps above the base \(\lambda L\). Thus
\(x_0=x_{\rm ref}+d_*-d_1\) and \(x_\Sigma=x_{\rm ref}+d_*-d_r\).
The report satisfies
\eqref{eq:range} with \(z=1\), since the last jump is \(d=d_r\)
and \(d_*-d_r<\rho/2\). The choice at position \(j\) affects
only the entries from \(i_j\) up to the next jump.

\proofstep{Bob's set}
Choose \(1-\rho<f<1-3\rho/4\) as the jump size in Bob's
default report \(E_t(1,f)\). For each \(j\in[r]\) choose
\(b_j<b_j^*<b_j+\delta\) as the jump size in \(E_{k_j}(1,b_j^*)\).
Bob takes the pointwise maximum of the default report and
the reports indexed by \(Y\),
\[
 B_Y=\max\bigl(\{E_t(1,f)\}\cup
                  \{E_{k_j}(1,b_j^*):j\in Y\}\bigr).
\]
This report also satisfies~\eqref{eq:range}. We can choose
\(x_{\rm ref},f,b_j^*\) and all \(2r\) gains on a common dyadic grid
with mesh between \(\eta/32\) and \(\eta/16\). Each interval
is wider than the mesh. The bases \(\lambda\) and \(\lambda L\)
are also dyadic. Multiplying by \(\lambda\) adds only
\(O(\log(1/\rho))\) fractional bits. All values are bounded
by a constant and \(1/\eta=O_\varepsilon(r)\), giving the
claimed bit length.

\proofstep{A common position}
If \(j\in X\cap Y\), then \(d_j<F_j\).
Against \(E_{k_j}(1,b_j)\) Alice prefers \(i_j\) to \(U\),
so Lemma~\ref{lem:switch} gives Bob at least \(m-k_j\) units.
On switching to \(B_Y\) his value at that quantity rises
strictly while his values at zero and one stay fixed.
By~\eqref{eq:wm} he cannot end up with at most one unit.
Alice therefore gets fewer than \(U\).

\proofstep{No common position}
Suppose \(X\cap Y=\varnothing\). For each \(j\in Y\) we first
give Bob the single jump in \(Z_j\). Alice prefers reaching
\(U\) to stopping at \(i_j\), since
\(d_j>G_{j-1}\ge H_{i_j}(Z_j)\). At each earlier \(i_{j'}\) with \(j'<j\)
she also prefers \(U\), since
\[
 d_{j'}>G_{j'}\ge H_{i_{j'}}(Z_j)
\]
by Corollary~\ref{cor:order} and \(\bar b_{j'}>b_j+\delta\).
Prices are nondecreasing between her jumps, and her first
jump exceeds \(P_{i_1}(Z_j)-P_1(Z_j)\) by~\eqref{eq:bounds}.
This excludes every positive quantity up to \(k_j\).
Lemma~\ref{lem:switch} gives Bob at most one unit.
For the jump at \(m-t\) use the comparison report
\(Z_{\rm base}=E_t(1,f+\delta)\). The same argument excludes
every positive quantity up to \(t\) for Alice, since
\(f+\delta<\bar b_j\) for every \(j\in[r]\).

If Bob reached \(m-t\) under \(B_Y\), take a term attaining
the maximum at his assigned quantity. The corresponding
comparison report, \(Z_{\rm base}\) or \(Z_j\), values that
quantity strictly more. Switching from this report to \(B_Y\)
leaves his value at his old quantity of zero or one unchanged.
This violates~\eqref{eq:wm}. Thus Alice reaches \(U\) by
Lemma~\ref{lem:switch}.
\end{proof}

\section{An Auction for Any Number of Bidders}\label{sec:many}

The two splits in Section~\ref{sec:attainable} have a useful
property. Each bidder keeps her entire optimal share in one
split and at least half in the other. With many bidders we
can still do this by packing units into equal bundles.
The bundle size depends on how many units lie outside the
largest share.

Why measure the supply this way? Suppose three bidders receive
\(m-2,1,1\) units in an optimum. To preserve the first bidder's
share in one allocation while giving the other two at least half
their shares, we need single units. Only two of them are needed
if the first bidder gets the remainder. For a more even split
we can use larger bundles. We include all powers of two as bundle
sizes in advance. Only the analysis needs to know which size
works for an optimum.

\begin{proposition}\label{prop:many}
For \(n\ge2\) bidders a single fixed range of allocations
attains \(\theta(c)\) of optimal welfare whenever values
satisfy~\eqref{eq:half}. Maximizing
welfare over this range and computing the associated
Vickrey--Clarke--Groves payments takes \(O(n^2\log(2m))\)
value queries and polynomial time in \(n\) and \(\log(2m)\)
under unit-cost arithmetic.
\end{proposition}

\begin{proof}
We divide the bidders into two groups to free enough units
for rounding. Index bidders by \(\ell=1,\ldots,n\) and write \(v_\ell\)
for bidder \(\ell\)'s valuation. In our range any bidder
\(\ell_*\) may take the remainder. For each bundle size \(g\)
that is a power of two at most \(m\), we distribute at most
\(9n\) whole bundles of \(g\) units among the other bidders
and give all remaining units to \(\ell_*\). We include every feasible allocation of this form and fix
an order to break ties before receiving the reports.

\proofstep{Covering an optimal allocation twice}
Fix an optimal allocation \((q_1,\ldots,q_n)\) of all units,
where \(q_\ell\) is bidder \(\ell\)'s share. Choose \(\ell_*\)
with the largest share. The other bidders receive
\(m_{\rm out}=m-q_{\ell_*}\) units in total. If \(m_{\rm out}<4n\),
single units already give the optimum. Otherwise take the
largest power of two \(g\le m_{\rm out}/(4n)\).

We divide the bidders into two groups, assigning each successive
bidder to the group with fewer units so far, breaking ties
arbitrarily. The difference never exceeds \(q_{\ell_*}\), the largest
amount we ever add to the smaller total. Thus each group holds
at least \(m_{\rm out}/2\) units. In turn we take each group and halve
its target quantities, leaving the other group's targets unchanged.
This frees at least \(m_{\rm out}/4\) units each time.

Let \(\tilde q_\ell\) denote bidder \(\ell\)'s target, either
\(q_\ell/2\) or \(q_\ell\). Each bidder \(\ell\ne\ell_*\) gets
\(g\lceil\tilde q_\ell/g\rceil\) units. Rounding up costs at most
\(ng\le m_{\rm out}/4\) units, so the remainder meets bidder
\(\ell_*\)'s target. Since \(g>m_{\rm out}/(8n)\), the other
bidders use at most \(m_{\rm out}/g+n<9n\) bundles. Thus both
allocations belong to the range. Bidder \(\ell\) keeps at least
her original value in one allocation. In the other she receives
at least \(\lceil q_\ell/2\rceil\) units, worth at least
\(v_\ell(q_\ell)/(2c)\) by~\eqref{eq:half}. The average welfare of the two
allocations is at least \(\theta(c)\OPT\).

\proofstep{Finding the best allocation}
Let \(\kappa\) count whole bundles. For each size \(g\) we
query each bidder at \(\kappa g\) and \(m-\kappa g\) for
all integers \(0\le\kappa\le9n\) with \(\kappa g\le m\). For fixed \(\ell_*,g\), standard
\technique{dynamic programming} as in
Dobzinski and Nisan~\cite[Lemma~3.6]{dn10} gives the best welfare
of the other bidders for each exact bundle count \(\kappa\). We add
the value of the remainder and maximize over \(\ell_*,g,\kappa\).
The same queries suffice to repeat the maximization with each
bidder's value set to zero. Each bidder pays the difference
between this maximum and the others' reported welfare at the
chosen allocation. Her utility equals her true value plus
the others' reported welfare less a constant independent of
her report. Reporting truthfully maximizes this sum.
\end{proof}

\section{Other Valuation Domains}\label{sec:domains}

Table~\ref{tab:domains} compares \(\theta(c)\) with the guarantees
under two familiar shape restrictions and with no bound on
the gains from combining lots. At quantity \(q\ge1\), the
marginal value is \(v(q)-v(q-1)\) and the average value is
\(v(q)/q\). Even a bidder whose average value never rises
can have a third unit worth more than her second.
For instance, her values for one, two and three units might
be two, two and three dollars. On this domain exact optimization
already takes linearly many queries, yet every fixed fraction
below one is attainable with few queries.

\begin{table}[H]
\centering
\caption{Guarantees and query upper bounds for computing a
truthful allocation of \(m\) units. In the second row
\(0<\gamma<1\) is the allowed fractional loss in welfare. The fourth row uses the two-lot
condition~\eqref{eq:two}.}\label{tab:domains}
\medskip
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
Valuations & Guarantee & Two bidders & \(n\) bidders \\
\midrule
Nonincreasing marginal values & \(1\) & \(O(\log(2m))\) & \(O(n^2\log^2(2m))\) \\
Nonincreasing average values & \(1-\gamma\) & \(O(\min\{m,1/\gamma\})\) & \(O(n\min\{m,n/\gamma\})\) \\
Subadditive values & \(3/4\) & \(O(\log(2m))\) & \(O(n^2\log(2m))\) \\
Two lots, \(c>1\) & \(1/2+1/(4c)\) & \(O(\log(2m))\) & \(O(n^2\log(2m))\) \\
Arbitrary nondecreasing values & \(1/2\) & \(2\) & \(O(n^2\log(2m))\) \\
\bottomrule
\end{tabular*}
\end{table}

\paragraph{Nonincreasing marginal values.}
If \(v(q)-v(q-1)\) is nonincreasing for both bidders, the
welfare of the split \((q,m-q)\) has nonincreasing first
differences. A \technique{binary search} for the first
nonpositive difference finds a maximum, with an endpoint
optimal if the sign never changes. Vickrey--Clarke--Groves
payments make this direct auction truthful. Dobzinski, Ron,
and Vondr{\'a}k~\cite[Section~3]{drv22} describe this search.
Their communication lower bound requires truthfulness of
strategies in the interactive protocol. Here each bidder
reports a table and the algorithm reads it.

For \(n\) bidders order all marginal values from largest to
smallest, breaking ties by bidder and then by increasing unit
index. The first \(m\) entries give an optimal allocation since
they form a prefix for each bidder. To find each prefix length
we use \technique{binary search} on its last index. We test
membership by computing the candidate's rank, with one binary
search in each of the other lists. Each rank test takes
\(O(n\log(2m))\) queries. For the payments we can repeat the
calculation without each bidder in turn.

\paragraph{Arbitrary nondecreasing values.}
Proposition~\ref{prop:many} proves the two rows of
Table~\ref{tab:domains} that assume the two-lot condition.
For arbitrary nondecreasing values, the same two allocations
preserve each bidder's entire share at least once, giving \(1/2\).
With two bidders we can simply auction all units as one lot.

Section~\ref{sec:result} explains why Theorem~\ref{thm:main}
rules out any fixed improvement over one half with
polylogarithmically many queries or bits of communication.

\subsection{Nonincreasing average values}\label{sec:averages}

Suppose \(v(q)/q\) is nonincreasing for positive \(q\). These
are the symmetric XOS valuations~\cite[Section~2]{fsw22}.
Nonincreasing marginal values imply this condition by averaging.
It implies subadditivity by comparing the average on each part
of a split with the average on their union.

\begin{proposition}\label{prop:averages}
For two bidders with nonincreasing average values, the
worst-case expected query complexity of guaranteeing
\(1-\gamma\) is
\(\Theta(\min\{m,1/\gamma\})\) for \(0<\gamma\le1/8\).
Exact optimization takes \(\Theta(m)\) queries. The upper bounds
hold for deterministic truthful auctions. The lower bounds hold
even without truthfulness for randomized algorithms attaining
the guarantee with probability at least \(2/3\) on every input.
\end{proposition}

Appendix~\ref{app:averages} proves Proposition~\ref{prop:averages}
and the \(n\)-bidder bound in the second row of Table~\ref{tab:domains}.
It also shows that guaranteeing \(1-\gamma\) for \(\gamma=O(1/m)\)
requires \(\Omega(m)\) bits of communication even without truthfulness.

\section{Discussion}\label{sec:discussion}

The auction designer can use one fixed range of allocations without
knowing how much bidders gain by combining lots. For fixed
\(c\) and \(n\), this range attains the best constant welfare
guarantee among deterministic truthful auctions using
polylogarithmically many queries. Even if the same factor \(c\)
covers every partition of a lot, no such auction can improve
on \(\theta(c)\) by any fixed positive amount.

How expensive is a fixed improvement? For two bidders with
\(O(\log m)\)-bit entries, sending one entire table takes
\(O(m\log m)\) bits. Reading both tables takes \(2m\) queries.
How close must a truthful auction come to these costs to
guarantee \(76\%\) for subadditive values?

Each move by one column in Figure~\ref{fig:intervals} costs a
factor of order \(r\) in interval length. As the target approaches
\(\theta(c)\), the number of columns grows. Can the exponent
in the lower bound be bounded away from zero independently
of the improvement? Section~\ref{sec:averages} gives linear
lower bounds for a loss of \(O(1/m)\) of optimal welfare.
Whether every fixed guarantee above \(\theta(c)\) requires
linear cost remains open in both models.

\Needspace{9\baselineskip}
\section*{AI Use Statement}

The human authors recognized a common structure here and
in their earlier work~\cite{lsx26}. In both settings, the
welfare guarantee restricts allocations, and truthfulness
turns those restrictions into bounds on price differences.
They saw how to combine these price comparisons with Dobzinski
and Nisan's example of complementary quantities~\cite[Section~5.2.4]{dn10}.

We used OpenAI Codex to search the literature, explore proof
strategies, and develop the proofs. Codex also helped us write
Python code, draft and revise the paper, and prepare
Figure~\ref{fig:intervals}.

With Codex we explored how to compare prices without using
reports that value only the full supply. In Section~\ref{sec:prices}
we put Alice's last jump at \(m-1\) units, leaving one unit
for Bob. Varying the size of this jump reveals the price
difference Alice faces.

We used SymPy, Z3, and cvc5 to check intermediate identities
and inequalities. We also used exact arithmetic to test the
encoding in Section~\ref{sec:encode} on examples with 39 units
and six values of \(c\). The proofs do not rely on these computations.

\begingroup
\small
\fontsize{9.5}{11}\selectfont
\bibliographystyle{alpha}
\bibliography{references}
\endgroup

\appendix
\section{The Two Jumps in Alice's Value}\label{app:base}

In the subadditive example of Section~\ref{sec:idea}, Alice's value rises by a dollar at
three units and again at nine. The first jump equals Bob's
value for one unit. Lemma~\ref{lem:switch} uses a slightly
smaller jump to leave room for further changes in Alice's
report. Throughout Appendix~A we take \(c=1\), hence
\(\lambda=1\), and a guarantee above three quarters.

\subsection{When does Alice reach nine units?}\label{app:example}

More generally, fix \(i\le t\) in \(I\) and let Bob report
\(w=\widehat E_t(T)\). Alice reports \(A_i(L,T,d)\), where \(d\ge0\)
and \(L=\max\{T,d\}\). For the ten-unit example we take
\(i=t=3\) and \(T=1\). As \(d\) varies, the critical value for
Alice to receive at least \(U\) units is \(H_i(w)\).

\begin{proof}[Proof of the comparison in Section~\ref{sec:idea}]
We first rule out missing both thresholds.
The better of \((t,m-t)\) and \((U,1)\) gives welfare
\(2L+2T\). An allocation missing both thresholds gives at most
\(L+2T\), which is at most three quarters of this benchmark
since \(L\ge T\). Giving Alice nothing is also insufficient.
Feasibility rules out meeting both thresholds.

Although Alice's first jump is outside~\eqref{eq:range},
the prices depend only on \(w\). We can therefore use
Lemma~\ref{lem:switch} with \(z=T\) to obtain
\(P_i(w)-P_1(w)<T\) on this very menu. By~\eqref{eq:menu}
Alice strictly prefers reaching \(i\) to every smaller positive
quantity. Her gain in utility from going on to \(U\) is
\(d-H_i(w)\). If it is positive she must reach \(U\). If it is
negative Bob must reach \(m-t\). At equality the comparison
leaves the tie open.
\end{proof}

There is also a simple way to bound the extra price of reaching
\(U\) from a single unit. We keep \(w\) fixed and let Alice report
\(A_i(y,0,y)\) for \(y>3T\). Without \(U\) her allocation can
yield welfare at most \(y+2T\), below three quarters of the
\(2y+T\) available at \((U,1)\). Comparing her assigned quantity
with one unit and letting \(y\) decrease to \(3T\) gives
\[
 H_i(w)\le P_U(w)-P_1(w)\le 3T .
\]

\subsection{Why the base value matters}\label{app:alternatives}

Keep Bob's original values for ten units. With a two-dollar
base and one-dollar jumps at three and nine, Alice values one,
three and nine units at two, three and four dollars. Both
\((3,7)\) and \((9,1)\) yield the optimum of five dollars.
The split \((4,6)\) misses both thresholds and yields four.

If Alice takes ten units instead of nine, Bob loses his first
dollar. Keeping Alice's one-dollar jump at three, we now need
a two-dollar jump at ten to tie \((10,0)\) with \((3,7)\). Subadditivity for nine units plus one requires a
base of at least two dollars. At this base the optimum is again
five and \((4,6)\) yields four. In both examples a guarantee
between \(3/4\) and \(4/5\) allows both thresholds to be missed.

\Needspace{12\baselineskip}
\section{Why the Three Reports Pass Every Pairwise Test}\label{app:cycle}

Step~\ref{step:payments} of Lemma~\ref{lem:lower} compares
payments across three reports by Bob, holding Alice's report
fixed. We show why no pair of these reports suffices for that
step and why \(\Delta>\Delta'\) matters.

\subsection{What each pair permits}\label{app:pairs}

For two reports giving Bob \(q<q'\) units, \technique{weak monotonicity}~\eqref{eq:wm}
requires the report receiving \(q'\) to value the extra units
at least as much as the other report does. Any extra payment
between the two gains deters both deviations. If Bob gets one unit in the last row
of Table~\ref{tab:prices}, the possible differences in cents are
\[
 \begin{array}{c@{\qquad}c@{\qquad}c}
  \text{one to seven} & \text{seven to eight or more}
                      & \text{one to eight or more}\\[2pt]
  [3,4] & [2,4] & [3,4]
 \end{array}
\]
where the last interval compares the last two rows.
No sum from the first two intervals lies in the third. If Bob
gets nothing in the last row, the first and third intervals
become \([7,11]\) and \([7,8]\), with the same conflict.

For general \(c\), fix Alice's report \(A^\tau\) from
Lemma~\ref{lem:lower}. Bob receives \(Q(R')\le1\),
\(Q(M)\in[m-t,m-k)\) and \(Q(D')\ge m-k\). From \(Q(M)\) to \(Q(D')\), report \(D'\) gains
\(b'\), more than the \(\Delta\) gained by \(M\) since
\(\Delta\le3\rho z<b'\). From \(Q(R')\) to \(Q(D')\), report
\(D'\) gains more than \(R'\) since they agree at \(Q(R')\)
and \(D'\) values \(Q(D')\) more. From \(Q(R')\) to \(Q(M)\),
report \(M\) gains more than \(R'\) because
\(\bar b-\xi>u>\bar b'\) and \(\lambda T\ge\lambda T'\).

\subsection{What changes when the two differences coincide}\label{app:equal}

The deviations \(M\) to \(D'\), \(D'\) to \(R'\) and \(R'\) to \(M\)
form a cycle. Rochet's \technique{cyclic monotonicity}
condition~\cite{roc87} requires their total gain in value to be
nonpositive, since the payments cancel. Step~\ref{step:payments}
gives a gain of \(\Delta-\Delta'\).

On the full domain~\eqref{eq:two}, weak monotonicity suffices
for truthful implementation by Saks and Yu~\cite[Theorem~1]{sy05},
since the inequalities are linear, hence the domain is convex,
and the set of quantities is finite. Thus no rule satisfying~\eqref{eq:wm}
on this domain can extend the choices in Table~\ref{tab:prices}.

For the same three quantities, suppose
\(b-\bar b=b'-\bar b'>0\), with \(b>b'\), \(T\ge T'\)
and \(0<\xi<b-b'\). Write \(v_{\rm low}\) for the common value of
\(Q(R')\) under \(D'\) and \(R'\). We set
\[
 \pi(R')=0,\qquad \pi(M)=\lambda T'+\bar b'-v_{\rm low},\qquad
 \pi(D')=\lambda T'+b'-v_{\rm low} .
\]
Under \(R'\), Bob is indifferent between \(Q(R')\) and \(Q(M)\),
and \(Q(D')\) costs more for the same value. Under \(D'\) he is
indifferent between \(Q(R')\) and \(Q(D')\), while \(Q(M)\) costs
more than its gain over \(Q(R')\). Under \(M\) he is indifferent
between \(Q(M)\) and \(Q(D')\). Both beat \(Q(R')\) since
\(\bar b-\xi>\bar b'\) and \(T\ge T'\). These payments apply
only to these three reports with Alice's report fixed.

\clearpage
\section{Nonincreasing Average Values}\label{app:averages}

\begin{proof}[Proof of Proposition~\ref{prop:averages}]
We use a fixed range for the upper bound. For the lower bound
we vary one bidder's values on a short interval whose location
the algorithm must find.

\proofstep{Rounding quantities}
For the upper bound with \(n\) bidders and \(0<\gamma<1\),
we allow a fractional welfare loss \(\gamma\) and choose the
bundle size \(g=\max\{1,\lfloor\gamma m/n\rfloor\}\).
We maximize welfare over all feasible assignments of whole
bundles and use Vickrey--Clarke--Groves payments. This takes
\(O(n\min\{m,n/\gamma\})\) queries. With \(g=1\) we obtain the optimum. Otherwise, write \(q_\ell\) for bidder \(\ell\)'s share in a
fixed optimum. We round her target \((1-\gamma)q_\ell\)
up to a multiple of \(g\).
Rounding costs at most \(ng\le\gamma m\) extra units.
Each bidder keeps at least \(1-\gamma\) of her value by
monotonicity if her quantity rises and by the average condition
if it falls.

\proofstep{Separating the possible optima}
We now take \(0\le\gamma\le1/8\) and \(m\ge2\).
Give both bidders value \(m+q\) at each positive quantity \(q\). Each interior
split yields \(3m\). We add a triangular increment of height
and half-width \(a_*=\lfloor4\gamma m\rfloor+1\).
For each center \(q_*=1,1+2a_*,1+4a_*,\ldots\) below \(m\),
write \(v^{(q_*)}\) for Alice's modified valuation. Its positive
entries are
\[
 v^{(q_*)}(q)=m+q+\max\{0,a_*-|q-q_*|\}.
\]
After the first unit each marginal value lies in \([0,2]\),
and every average is at least two. Thus averages never rise.
The optimum is \(3m+a_*\), attained when Alice gets \(q_*\) units. Since
\((1-\gamma)(3m+a_*)>3m\), success requires giving Alice
a quantity in the interval where her value changed.

These intervals are disjoint. Fix the random bits and run the
algorithm on the original tables. For every interval it misses,
the corresponding changed input gives exactly the same answers.
Its output can succeed on at most one of these missed intervals.
There are \(N_{\rm ctr}=\lceil(m-1)/(2a_*)\rceil\) centers. In expectation
the algorithm succeeds on at least \(2N_{\rm ctr}/3\) changed inputs,
so it makes at least \(2N_{\rm ctr}/3-1\) expected queries on the
original input. For \(N_{\rm ctr}<2\) or \(m=1\) a constant bound
suffices. If one bidder values each unit at one and the other
at zero, exchanging their roles requires different allocations.
Coupling the runs as in Theorem~\ref{thm:main} forces at least
one query with probability at least \(1/3\). Together these bounds give
\(\Omega(m/(1+\gamma m))\).
\end{proof}

\paragraph{Communication near the optimum.}
For \(0\le\gamma\le1/8\), the same centers give an \(\Omega(N_{\rm ctr})\) communication bound as
\(N_{\rm ctr}\) grows. Each bidder marks a subset of the centers. At
each positive quantity she adds the largest of her marked
increments to \(m+q\), or zero if she marks none. Bob places
the increment for \(q_*\) at \(m-q_*\). The marginal values after
the first unit still lie in \([0,2]\), so averages never rise.

A common mark yields \(3m+2a_*\). Since
\((1-\gamma)(3m+2a_*)>3m+a_*\), a successful allocation must
then collect two positive increments. Give any unsold units
to Bob. At the resulting complete split both increments must
come from the same center, since the intervals are disjoint.
Alice can send the index of the only possible center for her
quantity, or indicate that none exists. Checking the two marks
costs \(O(\log(2N_{\rm ctr}))\) bits in total and never gives a false
positive. The disjointness bound used
in Theorem~\ref{thm:main} now gives \(\Omega(m)\) bits when
\(\gamma=O(1/m)\), even without truthfulness.

\end{document}